\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={How fast limited independence approaches the correlation gap e/(e-1)},pdfauthor={Reperta Laboratory, Jehu Lara}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\title{How fast limited independence approaches\\ the correlation gap $e/(e-1)$}
\author{Reperta Laboratory \and Jehu Lara}
\date{25 December 2026\\[2pt]{\small Version 2.5}}
\begin{document}
\maketitle
\begin{abstract}
For monotone submodular functions on $n$ elements, the worst ratio between the best expected value under arbitrary dependence and under pairwise independence is known to tend to $e/(e-1)$ as $n$ grows. We determine the speed. The distance to the limit is of exact order $n^{-1/2}$, for arbitrary marginals and with explicit constants. The main step is a pairwise independent law, depending only on the marginals, that beats the factor $1-1/e$ by at least $1/(120\sqrt n)$ for every such function at once. Its covariances are made exact by an identity from the combinatorics of necklaces. For $t$-wise independence the exact order is $n^{-s/(s+1)}$ with $s=\lceil t/2\rceil$, again for arbitrary marginals and with one law for all functions. Passing from two to three improves the exponent, and passing from three to four does not. For equal marginals, and laws that may not depend on the function, we find the exact constant for every $t$. The amount by which the guaranteed fraction exceeds $1-1/e$, multiplied by $n^{s/(s+1)}$, tends to $\frac{s+1}{2se}\big(\frac{2s\,s!}{(2s)!}\big)^{1/(s+1)}$, which is $1/e$ for pairs. The central recursion for pairs is checked in Lean.
\end{abstract}


\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by an AI system (Claude, Anthropic) under the direction of the second author. \textbf{No person has checked the proofs line by line.} The three theorems are written proofs only. Single steps are verified in Lean (Section~\ref{ver}). Another AI system (GPT-6.3 Astra, OpenAI) looked for errors in the proofs of the three theorems and of Proposition~\ref{ratio} in several readings, and found none that affects the results. The errors of detail that it found are corrected here, and it has not seen the last corrections. None of this replaces a review by an expert.}}

\section{Question and results}\label{q}
Let $N$ be a set of $n$ elements and $f:2^N\to\mathbb R_{\ge0}$ monotone and submodular. Fix marginals $p\in[0,1]^N$. Write $f^+(p)$ for the largest $\E f(S)$ over all laws of a random set $S$ with $\Pr[i\in S]=p_i$, and $f^{(t)}(p)$ for the largest value when, in addition, the events $i\in S$ are $t$-wise independent. Let $G_t(n)$ be the supremum of $f^+(p)/f^{(t)}(p)$ over all $f$ and $p$ with $f^+(p)>0$. Mutual independence always achieves the fraction $1-1/e$ of $f^+$ \cite{ccpv,adsy}, and in fact the fraction $1-(1-1/n)^n$ for each $n$ \cite{cvz,rn}. Hence $G_t(n)\le e/(e-1)$.

Ramachandra and Natarajan introduced the pairwise independent correlation gap \cite{rn0} and proved $G_2(3)=4/3$ \cite{rn}. The value $4/3$ persists at $n=4$ and fails at $n=5$ \cite{r,ce}, where $G_2(5)=416/311$ \cite{eight}. Ramachandra proved $G_t(n)\to e/(e-1)$ for each fixed $t\ge2$ \cite{r}, with a function on equal blocks that we also use below. We know of no rate in the literature. We measure the distance to the limit by
\[
 \gamma_t(n)=\frac1{G_t(n)}-\Big(1-\frac1e\Big)\ \ge 0 ,
\]
the fraction of $f^+$ that is always guaranteed beyond $1-1/e$. Since $\gamma_t(n)\to0$, the distance $e/(e-1)-G_t(n)$ is of the same order as $\gamma_t(n)$.

\begin{thm}\label{main}
For every $n\ge1$,
\[
 \frac1{120\sqrt n}\ \le\ \gamma_2(n)\ \le\ \frac{0.757}{\lfloor\sqrt n\rfloor}.
\]
Moreover, for each $p$ there is one pairwise independent law $Q$ with marginals $p$ such that
\[
 \E_Q f\ \ge\ \Big(1-\frac1e+\frac1{120\sqrt n}\Big)\,\E_P f
\]
for every nonnegative monotone submodular $f$ and every law $P$ with marginals $p$.
\end{thm}

Let $\gamma_t^{=}(n)$ be the same quantity when $p$ ranges only over constant vectors. Clearly $\gamma_t(n)\le\gamma_t^{=}(n)$.

\begin{thm}\label{twise}
Let $t\ge2$ and $s=\lceil t/2\rceil$. There are positive constants $c_t$ and $C_t$ with
\[
 c_t\,n^{-s/(s+1)}\ \le\ \gamma_t(n)\ \le\ \gamma_t^{=}(n)\ \le\ C_t\,n^{-s/(s+1)}\qquad(n\ge1).
\]
Moreover, for each $p$ there is one $t$-wise independent law $Q$ with marginals $p$ such that $\E_Qf\ge(1-\frac1e+c_tn^{-s/(s+1)})\,\E_Pf$ for every nonnegative monotone submodular $f$ and every law $P$ with marginals $p$.
\end{thm}

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{lccccc}
\toprule
Independence & pairwise & $t=3,4$ & $t=5,6$ & $t=7,8$ & mutual\\
\midrule
Order of the distance & $n^{-1/2}$ & $n^{-2/3}$ & $n^{-3/4}$ & $n^{-4/5}$ & $n^{-1}$\\
\bottomrule
\end{tabular}
\end{center}
The orders are the same for arbitrary and for equal marginals. The upper bound is proved in Section \ref{high} and the lower bound in Section \ref{arb}.

In both theorems one law serves all functions. For such laws and equal marginals we have the exact constant. For $0<p<1$ let $\beta_t(n,p)$ be the largest $\beta$ for which some $t$-wise independent law $Q$ with all marginals $p$ satisfies $\E_Qf\ge\beta\,\E_Pf$ for every nonnegative monotone submodular $f$ and every law $P$ with all marginals $p$.

\begin{thm}\label{obl}
Let $t\ge2$ and $s=\lceil t/2\rceil$. Then
\[
 \lim_{n\to\infty}n^{s/(s+1)}\Big(\inf_{0<p<1}\beta_t(n,p)-1+\frac1e\Big)=K_s:=\frac{s+1}{2s\,e}\Big(\frac{2s\,s!}{(2s)!}\Big)^{1/(s+1)} .
\]
Here $K_1=\frac1e=0.3678\ldots$, $K_2=0.1913\ldots$, $K_3=0.1159\ldots$ and $K_4=0.0789\ldots$ In particular $\liminf_nn^{s/(s+1)}\gamma_t^{=}(n)\ge K_s$.
\end{thm}
The proof is in Section \ref{equal}. It reduces the question to a classical discrete moment problem for the size of the random set. If $1/p$ is an integer and at most $n$, this reduction is exact for finite $n$ (Proposition \ref{size0}). A law that is chosen after the function can do better on some instances. We do not know whether this changes the constant.

\subsection*{Where the exponents come from}
Let all marginals equal $p$. Independent sampling loses less than $1/e$ because single elements are not infinitesimal. This gives a gain of order $p$. Limited independence allows a second gain. The number of selected elements has mean $np$ and, under independence and for small $p$, nearly Poisson fluctuations. A $t$-wise independent law must copy the first $t$ moments of that number, but not the others. For pairs, for example, it can move a part of the variability into very rare large samples. The gain is of order $(np)^{-s}$. The same scale appears in a bound of Spencer for one event: if many equiprobable events are $t$-wise independent, $t$ is even and their expected number is $\mu$, the probability that none of them occurs is $O(\mu^{-t/2})$ \cite{spe}. The worst $p$ balances $p$ with $(np)^{-s}$, which gives $p=n^{-s/(s+1)}$. An instance built from $1/p$ disjoint blocks shows that no law does better in order.

\section{Two facts about monotone submodular functions}\label{basic}
Write $f(i\,|\,T)=f(T\cup\{i\})-f(T)$. This is nonnegative and does not increase when $T$ grows. For a law $P$ with marginals $p$ and any set $T$,
\begin{equation}\label{cover}
 \sum_i p_i\,f(i\,|\,T)=\E_P\sum_{i\in S}f(i\,|\,T)\ \ge\ \E_Pf(T\cup S)-f(T)\ \ge\ \E_Pf-f(T).
\end{equation}
Let $V=\E_Pf$. If $V=0$, all bounds below are trivial, so let $V>0$. For $0\le\theta\le1$ let $T(\theta)$ contain each $i$ independently with probability $\theta p_i$, and put $D(\theta)=V-\E f(T(\theta))$. The expectation is affine in each inclusion probability, and $f(i\,|\,T(\theta))=0$ when $i\in T(\theta)$. Therefore, for $\theta<1$,
\begin{equation}\label{ode}
 -D'(\theta)=\sum_i\frac{p_i}{1-\theta p_i}\,\E f(i\,|\,T(\theta))\ \ge\ D(\theta)+\theta\sum_ip_i^2\,\E f(i\,|\,T(\theta)).
\end{equation}
This is the standard argument \cite{ccpv} with its second-order term kept.

\section{A pairwise independent law built from slots}\label{slots}
Fix $0<\varepsilon<1$. Call $i$ \emph{small} if $p_i\le\varepsilon$ and \emph{large} otherwise, and let $C$ and $H$ be the two classes. Fix an integer $K\ge2$, put $h=1/(2K)$ and assume
\begin{equation}\label{load}
 h\sum_{i\in C}p_i\ \le\ 1 .
\end{equation}
A \emph{slot} with weights $a_i$, $\sum a_i\le1$, returns at most one element, and returns $i$ with probability $a_i$. All choices below are independent.
\begin{itemize}
\item \emph{Stage one.} Include each $i\in N$ with probability $p_i/2$. Call the result $T_0$.
\item \emph{Stage two.} Perform $K$ steps. Each step adds the outcome of a slot on $C$ with weights $hp_i$, and then each $i\in H$ with probability $hp_i$. Call the results $T_1,\ldots,T_K$.
\item \emph{Stage three.} Put $\alpha_i=hp_i/(1-hp_i)$ for $i\in C$. For each $r\ge2$ add the outcomes of $M(K,r)$ further slots on $C$, with weights $\alpha_i^r/(1+\alpha_i^r)$. Finally include each $i\in N$ with the probability that raises its total marginal to $p_i$.
\end{itemize}
Here $M(K,r)=\frac1r\sum_{d\mid r}\mu(d)K^{r/d}$ is the number of aperiodic necklaces of $r$ beads in $K$ colours. It is a nonnegative integer, and by the cyclotomic identity \cite{mr}
\begin{equation}\label{cyc}
 \prod_{r\ge1}(1-x^r)^{M(K,r)}=1-Kx\qquad(|x|<1/K).
\end{equation}

\begin{lem}\label{W}
The law $W$ of the final set is well defined and has marginals $p$. With $q_i=1-p_i$, for $i\ne j$ the events $i\in S$ and $j\in S$ are independent unless $i,j$ are both small, and then
\[
 \operatorname{Cov}(\mathbf 1_{i\in S},\mathbf 1_{j\in S})=-K\,q_iq_j\,\alpha_i\alpha_j .
\]
\end{lem}
\begin{proof}
A slot whose weights are $a_i=\beta_i/(1+\beta_i)$ misses both $i$ and $j$ with probability
\begin{equation}\label{pair}
 1-a_i-a_j=(1-a_i)(1-a_j)(1-\beta_i\beta_j).
\end{equation}
The $K=M(K,1)$ slots of stage two are of this form with $\beta_i=\alpha_i$. Those of level $r$ have $\beta_i=\alpha_i^r$. By (\ref{cyc}) the product of the factors $1-\beta_i\beta_j$ over all slots is $1-K\alpha_i\alpha_j$. The remaining choices are independent across elements, which gives the covariance of the complementary events, and it equals the one stated.

It remains to check that the construction is possible. The weights in a slot of level $r\ge2$ sum to at most $\sum_i\alpha_i^2\le\sum_ihp_i\le1$, because $\alpha_i\le1$ and $hp_i\le(1-hp_i)^2$ for $hp_i\le1/4$. The expected number of times that $i$ is returned at levels $r\ge2$ is at most $\sum_r(K\alpha_i)^r/r<\infty$, since $K\alpha_i=(p_i/2)/(1-hp_i)<1$. For a small $i$, replacing $x$ by $\alpha_i$ and by $\alpha_i^2$ in (\ref{cyc}) shows that all slots miss $i$ with probability
\[
 \prod_{r\ge1}(1+\alpha_i^r)^{-M(K,r)}=\frac{1-K\alpha_i}{1-K\alpha_i^2}\ \ge\ 1-K\alpha_i .
\]
Together with stage one the probability of missing $i$ so far is at least
\[
 \Big(1-\frac{p_i}2\Big)\Big(1-\frac{p_i/2}{1-hp_i}\Big)\ \ge\ 1-p_i ,
\]
where the last step follows from $h\le1/2$. For a large $i$ it is $(1-p_i/2)(1-hp_i)^K\ge(1-p_i/2)^2\ge1-p_i$. So the last inclusion probability lies in $[0,1]$.
\end{proof}

\begin{lem}\label{Q}
Put $\eta=h\varepsilon/(2-h\varepsilon)$. There is a law $Z$ with marginals $p$ such that $Q=(1-\eta)W+\eta Z$ is pairwise independent with marginals $p$.
\end{lem}
\begin{proof}
Let $\xi$ take the values $1/h$ and $-(1-h\varepsilon)/(h\varepsilon)$ with mean zero. Its variance is $(1-h\varepsilon)/(h^2\varepsilon)$. Given $\xi$, let $Z$ omit each small $i$ independently with probability $q_i(1+\xi\alpha_i)$ and include each large $i$ independently with probability $p_i$. These are probabilities. Indeed $q_i(1+\alpha_i/h)=q_i+q_ip_i/(1-hp_i)\le1$, and $\alpha_i\le h\varepsilon/(1-h\varepsilon)$ gives $1+\xi\alpha_i\ge0$. The marginals are $p$, and for small $i\ne j$ the covariance is $q_iq_j\alpha_i\alpha_j\E\xi^2=\frac{1-\eta}\eta\,K q_iq_j\alpha_i\alpha_j$, because $K=1/(2h)$ and $(1-\eta)/\eta=2(1-h\varepsilon)/(h\varepsilon)$. Both laws have the same marginals, so covariances of the mixture are averages, and they cancel.
\end{proof}

\section{Proof of the lower bound in Theorem \ref{main}}\label{lower}
\begin{lem}\label{stage}
Fix $f$, a law $P$ with marginals $p$, and $V=\E_Pf$. Let $B=\sum_{i\in H}p_i\,\E f(i\,|\,T_0)$. Then
\[
 V-\E f(T_K)\ \le\ (1-h)^K\big(V-\E f(T_0)\big)+hB .
\]
\end{lem}
\begin{proof}
Put $D_k=V-\E f(T_k)$, $A_k=\sum_{i\in C}p_i\E f(i\,|\,T_k)$ and $B_k=\sum_{i\in H}p_i\E f(i\,|\,T_k)$. By (\ref{cover}), $A_k+B_k\ge D_k$. In step $k$ the slot is independent of $T_{k-1}$ and gains exactly $hA_{k-1}$. Let $T'$ be the set after the slot and $Y$ the large elements added next, so $T_k=T'\cup Y$. Adding the elements of $Y$ one at a time and using submodularity,
\[
 f(T'\cup Y)-f(T')\ \ge\ \sum_{i\in Y}f\big(i\,|\,T'\cup(Y\setminus i)\big).
\]
The event $i\in Y$ is independent of $T'\cup(Y\setminus i)$, which is contained in $T_k$. So the expected gain is at least $hB_k$. Hence
\[
 D_k\le D_{k-1}-h(A_{k-1}+B_k)\le(1-h)D_{k-1}+h(B_{k-1}-B_k).
\]
The numbers $B_k$ are nonnegative and do not increase. Iterating gives the claim.
\end{proof}

\begin{proof}[Proof of the lower bound]
If $n\le484$ let $Q$ be the product law. For $n\ge2$ it guarantees the fraction
\[
 1-\Big(1-\frac1n\Big)^n\ \ge\ 1-\frac1e+\frac1{2en}\ \ge\ 1-\frac1e+\frac1{120\sqrt n},
\]
because $n\ln(1-1/n)\le-1-\frac1{2n}-\frac1{3n^2}$ and $\sqrt n\le22<60/e$. The case $n=1$ is trivial.

Let $n\ge485$. Take $K=\lceil2\sqrt n\,\rceil\ge45$, $h=1/(2K)\le1/(4\sqrt n)$ and $\varepsilon=16h<1$. Small elements satisfy $h\sum_{C}p_i\le hn\varepsilon=16h^2n\le1$, which is (\ref{load}). The set $T_0$ of stage one is $T(\frac12)$ in the notation of Section \ref{basic}, and we use (\ref{ode}). The large elements contribute at least $\theta\varepsilon\sum_{H}p_i\E f(i\,|\,T(\theta))\ge\theta\varepsilon B$ for $\theta\le1/2$, with $B$ as in Lemma \ref{stage}. So $(e^\theta D)'\le-\varepsilon B\,\theta e^\theta$ and
\[
 V-\E f(T_0)\ \le\ e^{-1/2}(V-\beta\varepsilon B),\qquad \beta=\int_0^{1/2}\theta e^\theta\,d\theta=1-\tfrac12\sqrt e=0.1756\ldots
\]
Insert this in Lemma \ref{stage}. The coefficient of $B$ becomes $h-16h\beta e^{-1/2}(1-h)^K$. Now $(1-h)^{1/(2h)}$ decreases with $h$, and at $K=45$ we have $16\beta e^{-1/2}(1-h)^K>1.03$. The coefficient is therefore negative. Since $K\ln(1-h)\le-\frac12-\frac h4$,
\begin{equation}\label{gainW}
 V-\E_Wf\ \le\ V-\E f(T_K)\ \le\ e^{-1-h/4}\,V .
\end{equation}
The first inequality holds because stage three only adds elements. Finally $\E_Qf\ge(1-\eta)\E_Wf$ with $\eta=16h^2/(2-16h^2)$, so
\[
 \frac{\E_Qf}V-\Big(1-\frac1e\Big)\ \ge\ \frac h{4e}\Big(1-\frac h8\Big)-\frac{8h^2}{1-8h^2}\Big(1-\frac1e+\frac h{4e}\Big).
\]
From $2\sqrt n>K-1$ we get $\sqrt n\ge\frac1{4h}(1-2h)$. After multiplication by this quantity the right side is decreasing in $h$, and at $h=1/90$ it equals $0.00867\ldots>1/120$.
\end{proof}
For large $n$ the constant obtained is $1/(16e)=0.0229\ldots$ We did not try to optimize it.

\section{The block instance and the upper bound in Theorem \ref{main}}\label{block}
Split $mk$ elements into $m$ blocks of $k$. Let $x_b$ be the selected fraction of block $b$ and
\[
 f=1-\prod_{b=1}^m(1-x_b).
\]
This is the function that Ramachandra used to prove $G_t(n)\to e/(e-1)$ \cite{r}. It is an average of unions, one for each choice of an element in every block. What is new here is the rate. Let all marginals be $1/m$. Selecting one whole block, uniformly at random, gives $f=1$, so $f^+=1$.

\begin{lem}\label{kappa}
Let $\kappa=\frac{(e-1)^2}{4(e-2)}=1.0276\ldots$ For all $x_1,\ldots,x_m\in[0,1]$,
\[
 e\prod_b(1-x_b)\ \ge\ 2-\sum_bx_b-\kappa\sum_bx_b^2 .
\]
The constant is best possible, already for $m=1$.
\end{lem}
\begin{proof}
Let $y$ be the largest of the $x_b$, and let $\Pi,Z,q$ be the product of $1-x_b$, the sum of $x_b$ and the sum of $x_b^2$ over the other indices. Completing the square,
\[
 e(1-y)=w(y)+\kappa\Big(y-\frac{2(e-2)}{e-1}\Big)^2,\qquad w(y)=2-y-\kappa y^2 .
\]
This settles $m=1$ and gives equality at $y=0.836\ldots$ Suppose $y\ge0.6136$. Then $w(y)<1$. Moreover $0\le1-\Pi\le Z$, so $w(y)(1-\Pi)\le Z$ and
\[
 e(1-y)\Pi\ \ge\ w(y)\Pi\ \ge\ w(y)-Z\ \ge\ w(y)-Z-\kappa q ,
\]
as required. Suppose $y\le0.6136$. The function $(-\ln(1-x)-x)/x^2$ increases on $(0,1)$ and is at most $0.896<\kappa$ at $0.6136$. Hence $e\prod(1-x_b)\ge\exp(1-\sum x_b-\kappa\sum x_b^2)\ge2-\sum x_b-\kappa\sum x_b^2$.
\end{proof}

\begin{prop}\label{pairblock}
If the law is pairwise independent inside each block, then
\[
 \E f\ \le\ 1-\frac1e+\frac\kappa e\Big(\frac1m+\frac1k-\frac1{mk}\Big).
\]
\end{prop}
\begin{proof}
Here $\E\sum x_b=1$ and $\E\sum x_b^2=\frac1m+\frac1k-\frac1{mk}$. Take expectations in Lemma \ref{kappa}.
\end{proof}
With $m=k=\lfloor\sqrt n\rfloor$, and marginal zero for the remaining elements, this gives $\gamma_2(n)\le(2\kappa/e)/\lfloor\sqrt n\rfloor$, where $2\kappa/e=0.7560\ldots$ The proof of Theorem \ref{main} is complete.

For laws that may depend on the function, square blocks are not the best choice in the limit. (For laws in which all sets of the same size have the same probability they are, by Proposition \ref{sizeas}, whose right side for $p=1/m$ and $n=mk$ is smallest at $m=k$ if $s=1$.) For $m=k$ choose a uniformly random transversal of the blocks with probability $1-\frac1k$, a uniformly random block with probability $\frac{k-1}{k^2}$, the full set with probability $\frac1{k^3}$, and otherwise the empty set. All marginals are $\frac1k$ and all pair probabilities are $\frac1{k^2}$, so this law is pairwise independent. A transversal gives $f=1-(1-\frac1k)^k$, and a block or the full set gives $f=1$. So
\[
 \E f=1-\Big(1-\frac1k\Big)^{k+1}+O(k^{-2})=1-\frac1e+\frac3{2e}\cdot\frac1k+O(k^{-2}),
\]
and $\frac3{2e}=0.5518\ldots$ The next proposition gives a smaller constant for blocks of another shape. The numbers $kx_b$ are integers, and this can be used when their mean $k/m$ is not an integer.
\begin{prop}\label{ratio}
Let $m=2d$ and $k=3d$. There is a constant $C$ such that every law with marginals $1/m$ that is pairwise independent inside each block satisfies
\[
 \E f\ \le\ 1-\frac1e+\frac{5(\kappa+1)}{6e}\cdot\frac1k+\frac C{k^2}.
\]
\end{prop}
\begin{proof}
Put $j_b=kx_b$, $Z=\sum_bx_b$, $q=\sum_bx_b^2$ and
\[
 R=\frac1{k^2}\sum_b(j_b-1)(j_b-2)=q-\frac{3Z}k+\frac{2m}{k^2} .
\]
Every summand of $R$ is nonnegative, because $j_b$ is an integer. We claim that for $k\ge49$
\begin{equation}\label{integer}
 e\prod_b(1-x_b)\ \ge\ 2-Z-\tfrac12q-\Big(\kappa-\tfrac12+\frac4k\Big)R-\frac C{k^2}.
\end{equation}
Since $\E Z=1$, $\E q=\frac1m+\frac1k-\frac1{mk}\le\frac5{2k}$ and $\E R\le\frac1k\big(\frac52-3+\frac43\big)=\frac5{6k}$, the expectation of the right side is at least $1-\frac56(\kappa+1)\frac1k-\frac C{k^2}$, with a new $C$. This proves the proposition for $k\ge49$, and for smaller $k$ we enlarge $C$.

Let $\psi(x)=(-\ln(1-x)-x)/x^2-\frac12=\sum_{i\ge3}x^{i-2}/i$. Suppose first that all $x_b\le0.6136$. Then
\[
 e\prod_b(1-x_b)=\exp\Big(1-Z-\tfrac12q-\sum_b\psi(x_b)x_b^2\Big)\ \ge\ 2-Z-\tfrac12q-\sum_b\psi(x_b)x_b^2 .
\]
The blocks with $j_b\in\{1,2\}$ contribute at most $Ck^{-3}$ each to the last sum, hence $C/k^2$ in total. If $j_b\ge3$ and $x_b\le\frac14$, then $\psi(x_b)\le0.103<\frac29(\kappa-\frac12)$ and $(j_b-1)(j_b-2)\ge\frac29j_b^2$. If $x_b>\frac14$, then $\psi(x_b)\le0.396$ and $(j_b-1)(j_b-2)\ge(1-\frac{12}k)j_b^2$, and $0.396\le(\kappa-\frac12)(1-\frac{12}k)$ for $k\ge49$. In both cases $\psi(x_b)x_b^2$ is at most $(\kappa-\frac12)$ times the summand of $R$. This gives (\ref{integer}).

Suppose now that the largest $x_b$ is $y>0.6136$. The proof of Lemma \ref{kappa} gives $e\prod(1-x_b)\ge2-Z-\kappa y^2$ in this case. We have $q\ge y^2$ and $R\ge y^2-3y/k$. So (\ref{integer}) follows from $(\kappa-\frac12+\frac4k)(y^2-\frac{3y}k)\ge(\kappa-\frac12)y^2$, that is, from $4y-3(\kappa-\frac12)-\frac{12}k\ge0$, which holds for $k\ge14$.
\end{proof}

\section{Higher independence on the block instance}\label{high}
We prove the upper bound in Theorem \ref{twise}. For $t=2$ it is Proposition \ref{pairblock}. Let $s\ge2$. It suffices to treat $(2s-1)$-wise independent laws. Write
\[
 u=\sum_bx_b-1,\qquad Z=1+u,\qquad \pi_j=\sum_bx_b^j .
\]
Give $u$ weight $1$ and $\pi_j$ weight $2(j-1)$. Let $\mathcal T$ be the sum of the monomials of weight at most $2s-1$ in the power series of $\exp\big(-u-\sum_{j=2}^s\pi_j/j\big)$. For $s=2$ this is $1-u+\frac{u^2}2-\frac{u^3}6-\frac{\pi_2}2(1-u)$.

\begin{lem}\label{poly}
There is a constant $C$, depending on $s$, with
\[
 e\prod_b(1-x_b)\ \ge\ \mathcal T-C\,Z^{s-2}\pi_{s+1}\qquad\text{on }[0,1]^m .
\]
\end{lem}
\begin{proof}
If $Z=0$, then all $x_b=0$, the left side is $e$ and $\mathcal T=\sum_{a<2s}1/a!<e$. Let $Z>0$. For $s=2$ the factor $Z^{s-2}$ is $1$. Put $y=Z^{s-2}\pi_{s+1}$. Since $\ln\pi_j$ is convex in $j$ and $\pi_1=Z$, for $2\le j\le s$
\begin{equation}\label{interp}
 \pi_j\le Z^{(s+1-j)/s}\,\pi_{s+1}^{(j-1)/s},\qquad \pi_2^s\le Zy .
\end{equation}
Also $(1-x)e^x\ge1-x^2$ gives $e\prod(1-x_b)\ge e^{-u}(1-\pi_2)$. Let $\mathcal T_0(u)=\sum_{a<2s}(-u)^a/a!$ be the part of $\mathcal T$ without any $\pi_j$. Call the other monomials mixed. Let $\delta\le1/2$ be a small constant. Constants $C$ may change from line to line, and $\zeta$ denotes a positive constant that can be taken as small as needed.

\emph{Case $|u|\le\delta$.} If $\pi_{s+1}$ exceeds the constant $\delta'=2^{-s-1}$, then $y$ is bounded below, $\mathcal T$ is bounded, and a large $C$ makes the right side negative. Otherwise all $x_b\le1/2$ and
\[
 e\prod(1-x_b)=\exp\Big(-u-\sum_{j\ge2}\frac{\pi_j}j\Big)\ \ge\ \exp\Big(-u-\sum_{j=2}^s\frac{\pi_j}j\Big)-C\pi_{s+1}.
\]
Put $\varpi=\pi_{s+1}^{1/(2s)}\le1$. By (\ref{interp}), $\pi_j\le C\varpi^{2(j-1)}$. A mixed monomial of weight at least $2s$ is at most a constant times $|u|^a\varpi^{b}$ with $b\ge2$ and $a+b\ge2s$, where the constant is $C'^{\,c}$ for a monomial with $c$ factors $\pi_j$. As $|u|,\varpi\le1$, the exponents can be lowered until $a+b=2s$ and $b\ge2$. For $0<\rho\le1$ the product $|u|^a\varpi^b$ is then at most $\rho^2u^{2s}$ if $\varpi\le\rho|u|$, and at most $\rho^{-2s}\varpi^{2s}$ otherwise. The absolute values of the coefficients, multiplied by the constants $C'^{\,c}$, have a sum of at most $\exp(1+\sum_{j=2}^sC'/j)$, which does not depend on $\rho$. So for small $\rho$ all these monomials together are at most $\frac14u^{2s}/(2s)!+C\varpi^{2s}$. The pure terms of degree at least $2s$ add up to at least $\frac12u^{2s}/(2s)!$. So the exponential is at least $\mathcal T-C\pi_{s+1}$, and $\pi_{s+1}\le Cy$ here.

\emph{Case $u\ge\delta$.} We have $e^{-u}-\mathcal T_0(u)\ge c\,u^{2s-1}$, since the quotient is positive and tends to $1/(2s-1)!$. By (\ref{interp}), $\pi_j\le Z^{(2s-1+j-sj)/s}y^{(j-1)/s}$, and $Z$ is comparable to $u$. A mixed monomial $u^a\prod\pi_j^{c_j}$ is therefore at most $C\,u^Ey^\theta$ with
\[
 \theta=\sum_jc_j\frac{j-1}s,\qquad E+(2s-1)\theta=a+\sum_jj\,c_j\ \le\ 2s-1 .
\]
The last inequality holds because the degree is at most the weight. The weight bound also gives $\theta<1$. So $E\le(2s-1)(1-\theta)$ and $u^Ey^\theta\le\zeta u^{2s-1}+Cy$. The same bound holds for $e^{-u}\pi_2$. Together, $\mathcal T-Cy\le e^{-u}(1-\pi_2)$.

\emph{Case $u\le-\delta$.} Now $Z<1$, so all $\pi_j\le\pi_2\le y^{1/s}$, and mixed monomials and $e^{-u}\pi_2$ are at most $Cy^{1/s}\le\zeta+Cy$. Moreover $e^{-u}-\mathcal T_0(u)\ge\delta^{2s}/(2s)!$. The claim follows as before.
\end{proof}

\begin{prop}\label{highblock}
Let $s\ge2$. On the block instance every $(2s-1)$-wise independent law satisfies $\E f\le1-\frac1e+C\big(\frac1m+k^{-s}\big)$, with $C$ depending only on $s$.
\end{prop}
\begin{proof}
As a polynomial in the indicators of the elements, $\pi_j$ has degree at most $j$ and $\mathcal T-CZ^{s-2}\pi_{s+1}$ has degree at most $2s-1$. Its expectation is thus the same as under the product law $\Pi$. Lemma \ref{poly} gives
\[
 e\,\E\prod(1-x_b)\ \ge\ e\Big(1-\frac1m\Big)^m-\E_\Pi\Big|e\prod(1-x_b)-\mathcal T\Big|-C\,\E_\Pi Z^{s-2}\pi_{s+1}.
\]
The expansion in the first case above also gives the reverse estimate, and outside that case both terms are at most $C(1+Z)^{2s-1}$. Therefore $|e\prod(1-x_b)-\mathcal T|\le C(u^{2s}+\pi_{s+1})$ everywhere: for $|u|>\delta$ because $(1+Z)^{2s-1}\le Cu^{2s}$ there, and for $|u|\le\delta$ and $\pi_{s+1}>\delta'$ because the left side is bounded. For a binomial variable $X$ with mean $\mu$ and an integer $r\ge1$ we have $\E X^r\le C_r(\mu+\mu^r)$, by expansion in falling factorials. The central moments satisfy the standard bound $\E(X-\mu)^{2s}\le C_s(\mu+\mu^s)$. Under $\Pi$ the number $kZ$ is binomial with mean $k$, so $\E u^{2s}\le Ck^{-s}$ and the moments of $Z$ are bounded. The number $kx_b$ is binomial with mean $k/m$, so
\[
 \E\pi_{s+1}\le C\,m\,k^{-s-1}\Big(\frac km+\Big(\frac km\Big)^{s+1}\Big)=C(k^{-s}+m^{-s}).
\]
The blocks are independent under $\Pi$, so $\E\pi_{s+1}^2=m\,\E x_1^{2s+2}+m(m-1)(\E x_1^{s+1})^2$, and the same moment bound shows that this is at most $C(k^{-2s}+m^{-2s})$. By the Cauchy--Schwarz inequality $\E Z^{s-2}\pi_{s+1}\le C(k^{-s}+m^{-s})$. Finally $(1-1/m)^m\ge e^{-1}(1-1/m)$.
\end{proof}
Take $m=\lfloor n^{s/(s+1)}\rfloor$ and $k=\lfloor n/m\rfloor$. Give the remaining $n-mk$ elements marginal $1/m$ as well and let $f$ ignore them. This proves the upper bound in Theorem \ref{twise}, with equal marginals.

\section{Arbitrary marginals and higher independence}\label{arb}
We prove the lower bound in Theorem \ref{twise}. For $t=2$ it is Theorem \ref{main}. Let $s\ge2$. It suffices to construct a $2s$-wise independent law. Constants in $O(\cdot)$, and $c>0$, depend only on $s$. We may assume $n\ge n_0$ with $n_0$ depending only on $s$, since the bound $1-(1-1/n)^n$ quoted in Section \ref{q} gives the product law a gain of at least $1/(2en)$ for each smaller $n$. Put
\[
 \Lambda=n^{1/(s+1)},\qquad \varepsilon=\Lambda^{-s}=\Lambda/n,\qquad h=1/\Lambda,\qquad \theta=1+\varepsilon/2,\qquad m=2s+1 .
\]
Let $C$ be the set of $i$ with $p_i\le\varepsilon$ and $H$ its complement. Then $\sum_Cp_i\le n\varepsilon=\Lambda$. Write $J_\mu$, $N_\mu$ for independent Poisson variables of mean $\mu$, and $\E_\mu$ for the expectation when $L$ is Poisson of mean $\mu$.

\subsection*{Step 1. The law}
\begin{lem}\label{size}
There is $\bar c>0$ such that for $0<c_1\le\bar c$, $\omega=c_1\Lambda^{-s}$ and $n\ge n_0(s)$ there is a function $\chi$ on the integers with $|\chi|\le\min(\frac12,O(c_1))$, supported on $|\ell-\Lambda|\le\sqrt\Lambda$, and
\begin{equation}\label{mom}
 \E_\Lambda[\chi(L)\,(L)_r]+\omega(2\Lambda)^r=0\qquad(0\le r\le2s).
\end{equation}
\end{lem}
\begin{proof}
Since $\E_{2\Lambda}(L)_r=(2\Lambda)^r$, the conditions say $\E_\Lambda[\chi x^j]=-\omega\,\E_{2\Lambda}x^j$ for $0\le j\le2s$, where $x=(L-\Lambda)/\sqrt\Lambda$. The right sides are $O(\omega\Lambda^{j/2})=O(c_1)$. Let $\chi$ be a polynomial of degree $2s$ in $x$ on its support. The matrix of the linear system is the Gram matrix of $1,x,\ldots,x^{2s}$ on $[-1,1]$ under the normalized Poisson law. As $\Lambda\to\infty$ it tends to the corresponding Gaussian matrix, which is invertible.
\end{proof}

Draw $L$ times independently. Each draw returns $i\in C$ with probability $hp_i$ and nothing with the remaining probability. Let $N=(N_i)_{i\in C}$ count the draws, and let $Z=\{i:N_i>0\}$. If $L$ is Poisson of mean $\mu$, the $N_i$ are independent Poisson variables of mean $h\mu p_i$. For any $L$ and distinct $i\in A$,
\begin{equation}\label{fact}
 \E\Big[\prod_{i\in A}N_i\,\Big|\,L\Big]=(L)_{|A|}\prod_{i\in A}hp_i .
\end{equation}
For a function $F$ on the subsets of $C$ let $\widetilde F(N)=\sum_{T}F(T)\prod_{i\in T}N_i\prod_{i\in C\setminus T}(1-N_i)$ be its multilinear extension, evaluated at the counts. It equals $F(Z)$ if no count exceeds one. Define $Q$ on the subsets of $C$ by
\[
 \E_QF=\E_\Lambda\big[(1+\chi(L))\,\widetilde F(N)\big]+\omega\,\E_{2\Lambda}\widetilde F(N),
\]
and let $Q$ include each $i\in H$ independently with probability $p_i$.

\begin{lem}\label{positive}
For $n\ge n_0$ this $Q$ is a probability law with marginals $p$, and it is $2s$-wise independent.
\end{lem}
\begin{proof}
For $A\subseteq C$ with $|A|=r\le2s$, (\ref{fact}) and (\ref{mom}) give
\[
 \E_Q\prod_{i\in A}\mathbf 1_{i\in S}=\big(\E_\Lambda(L)_r+\E_\Lambda[\chi(L)(L)_r]+\omega(2\Lambda)^r\big)h^r\prod_{i\in A}p_i=\prod_{i\in A}p_i .
\]
With $A=\emptyset$ the total mass is one. It remains to show $Q(T)\ge0$. If $p_i=0$ for some $i\in T$, then $Q(T)=0$, so let $p_i>0$ on $T$. The second part of $Q(T)$ is $\omega\prod_{T}2p_i\prod_{C\setminus T}(1-2p_i)\ge0$, as $2\varepsilon\le1$. In the first part the factor $1+\chi$ lies between $\frac12$ and $\frac32$. Under $\E_\Lambda$ the $N_i$ are independent of mean $p_i$. For $i\notin T$ the factor $1-N_i$ has positive part of mean $e^{-p_i}$ and negative part of mean
\begin{equation}\label{nu}
 \nu_i=\E(N_i-1)_+=e^{-p_i}-1+p_i\ \le\ p_i^2/2 .
\end{equation}
Hence the product has a positive part of mean $\Pi_+$ and a negative part of mean $\Pi_-$, and the ratio of $\Pi_++\Pi_-$ to $\Pi_+-\Pi_-$ is
\[
 \prod_{i\in C\setminus T}\frac{e^{-p_i}+\nu_i}{1-p_i}\ \le\ \prod_{i\in C}\Big(1+\frac{p_i^2}{1-p_i}\Big)\ \le\ \exp\Big(2\sum_{i\in C}p_i^2\Big)\ \le\ e^{2\varepsilon\Lambda}\ \le\ 2 ,
\]
because $\varepsilon\Lambda=\Lambda^{1-s}\to0$. A ratio of at most $2$ means $\Pi_+\ge3\Pi_-$, so $\frac12\Pi_+-\frac32\Pi_-\ge0$.
\end{proof}

\begin{lem}\label{rep}
Let $F$ be monotone and submodular on the subsets of $C$. Then $\E_{2\Lambda}\widetilde F(N)\ge\E_{2\Lambda}F(Z)$ and, with $X=\sum_Cp_i^2$,
\[
 \E_\Lambda\big[(1+\chi(L))\big(\widetilde F(N)-F(Z)\big)\big]\ \ge\ -\tfrac34\big(e^{2X}-1\big)\sum_{a\in C}p_a^2\,\E_\Lambda F(a\,|\,Z).
\]
\end{lem}
\begin{proof}
In the first claim both sides are product laws, with inclusion probabilities $2p_i$ and $1-e^{-2p_i}\le2p_i$. For the second, put $k_i=N_i-1$ for $i\in Z$ and expand the multilinear extension around the indicator of $Z$:
\[
 \widetilde F(N)=\sum_{A\subseteq Z}\Big(\prod_{i\in A}k_i\Big)\partial_AF,\qquad \partial_AF=\sum_{B\subseteq A}(-1)^{|B|}F(Z\setminus B).
\]
The term $A=\emptyset$ is $F(Z)$, and the terms with $|A|=1$ are nonnegative. Let $|A|\ge2$ and choose any $a\in A$. Pairing $B$ with $B\cup\{a\}$ gives $\partial_AF=\sum_{B\subseteq A\setminus a}(-1)^{|B|}F(a\,|\,Z\setminus(B\cup a))$. All these marginal values lie between $0$ and $F(a\,|\,Z\setminus A)$, and $2^{|A|-2}$ of them have a negative sign. So $\partial_AF\ge-2^{|A|-2}F(a\,|\,Z\setminus A)$.

Under $\E_\Lambda$ the set $Z\setminus A$ is independent of the counts in $A$. The event that all these counts vanish has probability $\exp(-\sum_Ap_i)$, and on it $Z=Z\setminus A$. Therefore $\E_\Lambda F(a\,|\,Z\setminus A)\le\exp(\sum_Ap_i)\,\E_\Lambda F(a\,|\,Z)$. By (\ref{nu}) and $e^{p_i}\le2$ the total loss is at most
\[
 \tfrac32\sum_{|A|\ge2}2^{|A|-2}\prod_{i\in A}p_i^2\cdot\E_\Lambda F(a_A\,|\,Z)\ \le\ \tfrac34\sum_{a\in C}p_a^2\,\E_\Lambda F(a\,|\,Z)\sum_{\emptyset\ne B\subseteq C\setminus a}\ \prod_{i\in B}2p_i^2 ,
\]
and the last sum is at most $e^{2X}-1$.
\end{proof}

\subsection*{Step 2. Comparison with independent copies}
Fix $f$. Adding a positive constant to $f$ only helps, so let $f(\emptyset)=0$. If then $f^+(p)=0$, there is nothing to prove. Otherwise let $P$ be a law with marginals $p$ that attains $f^+(p)$, and scale $f$ so that $\E_Pf=1$. This covers all other $P$, because $Q$ depends only on $p$. Every law with marginals at most $p$ gives $f$ an expectation of at most $1$. Put $D=1-f$. Let $S_1,S_2,\ldots$ and $S_1',S_2',\ldots$ be independent with law $P$ and
\[
 g(i,j)=\E\,D\Big(\bigcup_{a\le i}(S_a\cap C)\ \cup\ \bigcup_{b\le j}(S_b'\cap H)\Big),\qquad \sigma(i,j)=g(i,j)-g(i+1,j)-g(i,j+1).
\]
Let $\Delta_1,\Delta_2$ be the forward differences in $i$ and $j$.

\begin{lem}\label{grid}
We have $g(0,0)=1$ and $\sigma\ge0$. The function $g$ does not increase in $i$ or $j$, $-\Delta_2g(i,j)$ does not increase in $j$, and $|g(i,j)|\le i+j+1$, hence $\sigma(i,j)\le3(i+j+2)$.
\end{lem}
\begin{proof}
Let $T$ be the union in $g(i,j)$ and $S$ an independent copy. Submodularity gives $f(T\cup(S\cap C))+f(T\cup(S\cap H))\ge f(T)+f(T\cup S)$ and $\E f(T\cup S)\ge\E f(S)=1$. Taking expectations, $(1-g(i+1,j))+(1-g(i,j+1))\ge1-g(i,j)+1$. Monotonicity in $i$ and $j$ is clear, and $-\Delta_2g(i,j)=\E f(S\cap H\,|\,T)$ does not increase when $T$ grows. Finally $f(T)$ is at most the sum of the values $f(S_a)$ and $f(S'_b)$.
\end{proof}

\begin{lem}\label{copies}
Let $Z_\ell$ be the set returned by $\ell$ draws, and let $Y$ contain each $i\in H$ independently with probability $p_i$. Then $\E D(Z_\ell\cup Y)\le\Gamma(\ell):=\E\,g\big(\mathrm{Bin}(\ell,h),J_\theta\big)$.
\end{lem}
\begin{proof}
Let $\mathcal D$ be the class of functions $D=\mathrm{const}-f$ with $f$ monotone submodular. Define operators on set functions by
\[
 (\mathcal A D)(T)=\E D(T\cup Z_1),\qquad (\mathcal BD)(T)=(1-h)D(T)+h\,\E D(T\cup(S\cap C)).
\]
Both are monotone and map $\mathcal D$ to itself. For $D\in\mathcal D$, (\ref{cover}) on $C$ gives $\mathcal AD(T)=D(T)-h\sum_Cp_if(i\,|\,T)\le\mathcal BD(T)$. Hence $\mathcal A^\ell D\le\mathcal A^{\ell-1}\mathcal BD\le\cdots\le\mathcal B^\ell D$, which settles the draws. For the large elements let each $i\in H$ arrive at rate $p_i$, up to time $\theta$. The generator is $\mathcal GD(T)=-\sum_Hp_if(i\,|\,T)$. By (\ref{cover}) on $H$ it is at most $\mathcal G'D(T)=\E D(T\cup(S\cap H))-D(T)$ on $\mathcal D$, and $\mathcal G'$ generates the copies $S'_b\cap H$ at rate one. Both semigroups are monotone and preserve $\mathcal D$. So
\[
 e^{\theta\mathcal G}D-e^{\theta\mathcal G'}D=\int_0^\theta e^{v\mathcal G}(\mathcal G-\mathcal G')e^{(\theta-v)\mathcal G'}D\,dv\ \le\ 0 .
\]
At time $\theta$ the element $i$ is present with probability $1-e^{-\theta p_i}$. This is at most $p_i$, because $-\ln(1-p_i)\ge p_i+p_i^2/2\ge\theta p_i$ for $p_i\ge\varepsilon$. As $D$ does not increase, replacing these probabilities by $p_i$ lowers the expectation.
\end{proof}

Apply Lemma \ref{rep} to $F(T)=\E f(T\cup Y)$. Under $\E_\Lambda$ each $i\in C$ belongs to $Z$ with probability $1-e^{-p_i}$. If the means $p_i$ are replaced by $\tau p_i$, the derivative of $\E F(Z)$ in $\tau$ is $\sum_Cp_a\E F(a\,|\,Z)$, which does not increase in $\tau$. At $\tau=1$ it is thus at most $\E_\Lambda F(Z)\le1$. So the loss in Lemma \ref{rep} is at most $\frac34(e^{2X}-1)\varepsilon=O(\varepsilon^2\Lambda)=O(\Lambda^{1-2s})$, as $X\le\varepsilon\Lambda\le1$. Since $s\ge2$ this is $O(\Lambda^{-s-1})$. With Lemma \ref{copies},
\begin{equation}\label{total}
 \E_QD\ \le\ \E_\Lambda\Gamma(L)+\Big\{\E_\Lambda[\chi(L)\Gamma(L)]+\omega\,\E_{2\Lambda}\Gamma(L)\Big\}+O(\Lambda^{-s-1}).
\end{equation}

\subsection*{Step 3. The main term}
If $L$ is Poisson of mean $\Lambda$, then $\mathrm{Bin}(L,h)$ is Poisson of mean $1$, so $\E_\Lambda\Gamma(L)=\E g(N_1,J_\theta)$. The derivative of $e^\tau\E g(N_\tau,J_\tau)$ is $e^\tau\E[g+\Delta_1g+\Delta_2g](N_\tau,J_\tau)=-e^\tau\E\sigma(N_\tau,J_\tau)$. With $g(0,0)=1$,
\[
 \E g(N_1,J_1)=\frac1e-\Sigma,\qquad \Sigma=\int_0^1e^{\tau-1}\,\E\sigma(N_\tau,J_\tau)\,d\tau\ \ge0 .
\]
Let $\beta=\E[-\Delta_2g(N_1,J_{3/2})]\ge0$. The derivative of $\E g(N_1,J_\tau)$ in $\tau$ is $\E\Delta_2g(N_1,J_\tau)\le-\beta$ for $\tau\le\frac32$. Hence
\begin{equation}\label{mainterm}
 \E_\Lambda\Gamma(L)\ \le\ \frac1e-\Sigma-\frac\varepsilon2\,\beta .
\end{equation}

\subsection*{Step 4. The correction}
Let $\bar g(i)=\E g(i,J_\theta)$ and $b_k=\E\Delta^k\bar g(N_1)$. By Lemma \ref{grid}, $|b_k|\le2^kO(k+1)$. The Charlier polynomials
\[
 C_k(\ell)=\sum_{j=0}^k(-1)^{k-j}\binom kj\frac{(\ell)_j}{\Lambda^j}
\]
satisfy $\E_\Lambda C_jC_k=\delta_{jk}\,k!\,\Lambda^{-k}$, $\E_{2\Lambda}C_k=1$ and $\E_{2\Lambda}|C_k|\le3^k$. Newton's formula gives $\Gamma(\ell)=\sum_k\frac{(\ell)_k}{\Lambda^kk!}\Delta^k\bar g(0)$. Inserting $(\ell)_k\Lambda^{-k}=\sum_j\binom kjC_j(\ell)$ and $b_j=\sum_{k\ge j}\Delta^k\bar g(0)/(k-j)!$,
\[
 \Gamma(\ell)=\sum_{k\ge0}\frac{b_k}{k!}\,C_k(\ell).
\]
All series converge absolutely. By (\ref{mom}), $\E_\Lambda[\chi C_k]=-\omega\,\E_{2\Lambda}C_k=-\omega$ for $k\le2s$. So these terms cancel in the braces of (\ref{total}). For $k>2s$ the Cauchy--Schwarz inequality gives $|\E_\Lambda[\chi C_k]|\le O(c_1)\sqrt{k!\,\Lambda^{-k}}$, and these terms add up to $O(\Lambda^{-s-1/2})$. What remains is $\omega\sum_{k>2s}b_k/k!$. Since $b_k$ is the $k$-th derivative of $x\mapsto\E\bar g(N_{1+x})$ at $x=0$, Taylor's formula gives
\begin{equation}\label{brace}
 \Big\{\cdots\Big\}=\omega\int_0^1\frac{(1-x)^{2s}}{(2s)!}\,\E\,\Delta_1^m g(N_{1+x},J_\theta)\,dx+O(\Lambda^{-s-1/2}).
\end{equation}
Let $E$ be the shift $Eg(i,j)=g(i,j+1)$. By definition $\Delta_1g=-Eg-\sigma$, and by iteration
\begin{equation}\label{iter}
 \Delta_1^mg=(-1)^mE^mg-\sum_{r=0}^{m-1}(-1)^r\Delta_1^{m-1-r}E^r\sigma .
\end{equation}
Here $m$ is odd. Next we bound $E^mg$ from below. For $i\ge1$ the definition of $\sigma$ gives $g(i,j)=-\Delta_2g(i-1,j)-\sigma(i-1,j)\ge-\sigma(i-1,j)$. For $i=0$, since $-\Delta_2g(0,\cdot)$ does not increase and $\beta\ge e^{-5/2}(-\Delta_2g(0,0))$, we have $g(0,j)\ge1-e^{5/2}\beta j$. Therefore, for $1\le\mu\le2$,
\[
 \E g(N_\mu,J_\theta+m)\ \ge\ e^{-2}-O(\beta)-\E\big[\mathbf 1_{N_\mu\ge1}\,\sigma(N_\mu-1,J_\theta+m)\big].
\]
Insert this and (\ref{iter}) in (\ref{brace}). The integral of $(1-x)^{2s}/(2s)!$ is $1/m!$, so
\begin{equation}\label{almost}
 \Big\{\cdots\Big\}\ \le\ -\omega\Big(\frac{e^{-2}}{m!}-O(\beta)\Big)+\omega\,O(R)+O(\Lambda^{-s-1/2}),\qquad R=\sum_{i,j\ge0}\frac{3^{i+j}}{i!\,j!}\,\sigma(i,j).
\end{equation}
Indeed, all terms with $\sigma$ are bounded by finitely many expectations $\E\sigma(N_\mu+a,J_\theta+r)$ with $-1\le a\le m$ and $0\le r\le m$, where $\sigma(-1,j)$ is read as $0$. The weight of $\sigma(i,j)$ in them is at most $O(1)\,2^{i+j}(1+i+j)^{2m}/(i!\,j!)$.

\subsection*{Step 5. Conclusion}
In $\Sigma$ the weight of $\sigma(i,j)$ is $\int_0^1e^{-1-\tau}\tau^{i+j}d\tau/(i!\,j!)\ge e^{-2}2^{-(i+j)}/(i!\,j!)$. Split $R$ at $i+j=B$, where $6^B=\sqrt\Lambda$. The part with $i+j\le B$ is at most $e^2\sqrt\Lambda\,\Sigma$. By Lemma \ref{grid} the rest is at most $\sum_{q>B}3(q+2)6^q/q!=O(\Lambda^{-1})$. As $\omega\sqrt\Lambda\to0$, for $n\ge n_0$
\[
 \omega\,O(R)\ \le\ \tfrac12\Sigma+O(\Lambda^{-s-1}).
\]
Combine this with (\ref{total}), (\ref{mainterm}) and (\ref{almost}), and recall $\omega=c_1\varepsilon$:
\[
 \E_QD\ \le\ \frac1e-\frac12\Sigma-\varepsilon\beta\Big(\frac12-O(c_1)\Big)-\frac{c_1e^{-2}}{m!}\,\Lambda^{-s}+O(\Lambda^{-s-1/2}).
\]
Fix $c_1$ so small that the parenthesis is nonnegative. This is possible because the constant in $O(c_1)$ does not depend on $c_1$. For $n\ge n_0$ we get $\E_QD\le\frac1e-c\,\Lambda^{-s}=\frac1e-c\,n^{-s/(s+1)}$, that is, $\E_Qf\ge1-\frac1e+c\,n^{-s/(s+1)}$. The proof of Theorem \ref{twise} is complete.\hfill$\square$

\medskip
The two alternatives for the reference function are visible here. If large elements matter, then $\beta$ is bounded below and their second-order term $\varepsilon\beta/2$ pays. If they do not, the rare samples of double size gain $\omega$. The slack $\Sigma$ pays for functions between the two.

\section{Equal marginals: proof of Theorem \ref{obl}}\label{equal}
Let all marginals equal $p\in(0,1)$, and let $\lambda=np$. Assume $f(\emptyset)=0$, as in Section \ref{arb}, and put $V=\E_Pf$. Let $R_\ell$ be a uniformly random set of $\ell$ elements and $d(\ell)=V-\E f(R_\ell)$. Going from $R_\ell$ to $R_{\ell+1}$ adds a uniform element of the complement. By (\ref{cover}),
\[
 d(\ell+1)\le\Big(1-\frac1{p(n-\ell)}\Big)d(\ell),\qquad d(\ell+1)\le d(\ell).
\]
Let $U(0)=1$ and $U(\ell+1)=\max\big(0,1-\frac1{p(n-\ell)}\big)U(\ell)$. Then $d(\ell)\le U(\ell)V$ for all $\ell$. This is clear by induction while the factor is nonnegative. If the factor is negative, the first inequality gives $d(\ell+1)\le0$ when $d(\ell)\ge0$, and the second gives it when $d(\ell)<0$. In particular $U(n)=0$. If $L$ is a random size, the law of $R_L$ is $t$-wise independent with marginals $p$ exactly when $L$ has the same first $t$ moments as a binomial variable $\mathrm{Bin}(n,p)$. Write $\E_0$ for the binomial law and let $\omega_t(n,p)$ be the least value of $\E U(L)$ over all laws of $L$ on $\{0,\ldots,n\}$ with these $t$ moments.

\begin{prop}\label{size0}
We have $\beta_t(n,p)\ge1-\omega_t(n,p)$. If $1/p=m$ is an integer and $m\le n$, then
\begin{equation}\label{exactU}
 \beta_t(n,p)=1-\omega_t(n,p)\qquad\text{and}\qquad U(\ell)=\binom{n-\ell}m\Big/\binom nm .
\end{equation}
\end{prop}
\begin{proof}
The first claim follows from $d(\ell)\le U(\ell)V$. Let $1/p=m\le n$. The two formulas for $U$ agree because $1-\frac m{n-\ell}=\frac{n-\ell-m}{n-\ell}$. Fix a set $B$ of $m$ elements and let $f(S)=1$ if $S$ meets $B$, and $f(S)=0$ otherwise. This function is monotone and submodular. A law that selects exactly one uniformly random element of $B$, and the other elements independently with probability $p$, shows that $f^+=1$. The set $R_\ell$ misses $B$ with probability $\binom{n-m}\ell/\binom n\ell=U(\ell)$, as in \cite{r}. Let $Q$ be any $t$-wise independent law with marginals $p$. The average of $\E_Q(f\circ\sigma)$ over all permutations $\sigma$ of the ground set is $1-\E U(|S|)\le1-\omega_t(n,p)$. So some $f\circ\sigma$ has at most this value, while its maximum over all laws is $1$.
\end{proof}

If $1/p$ is an integer and at most $n$, then by (\ref{exactU}) the differences of $U$ alternate in sign, since $(-1)^j\Delta^jU(\ell)=\binom{n-\ell-j}{m-j}/\binom nm\ge0$. So $\omega_t(n,p)$ is a discrete moment problem of the kind solved by Pr\'ekopa \cite{prek}. For $t=2$ some optimal law then uses only two adjacent sizes and $n$, as in the pairwise independent law with equal marginals that is used in \cite{rn0,r} and goes back to Boros and Pr\'ekopa \cite{bp}. For example $\omega_2(6,\frac13)=\frac4{15}$, with sizes $1,2,6$. For other $p$ this can fail. For $n=3$ and $p=\frac23$ the sizes $1,2,3$ give $\frac5{24}$, and the sizes $0,2,3$ give $\omega_2(3,\frac23)=\frac7{36}$.

\begin{prop}\label{sizeas}
Let $a_s=s!/(2s)!$. As $p\to0$ and $\lambda=np\to\infty$,
\[
 1-\omega_t(n,p)\ \ge\ 1-\frac1e+\frac{1-o(1)}e\Big(\frac p2+\frac{a_s}{\lambda^s}\Big).
\]
If $1/p$ is an integer, the reverse inequality holds with $1+o(1)$ in place of $1-o(1)$.
\end{prop}
\begin{proof}
Let $x_1<\dots<x_s$ be the zeros of the Hermite polynomial $He_s(x)=\prod_i(x-x_i)$, and let $w_1,\dots,w_s$ be the weights of the Gauss quadrature at these points for a standard normal variable $\xi$. This quadrature is exact up to degree $2s-1$. As $\E He_s(\xi)^2=s!$, its moment of order $2s$ is smaller than that of $\xi$ by exactly $s!$. Under $\E_0$ the variable $x=(L-\lambda)/\sqrt\lambda$ tends to $\xi$ with all moments.

\emph{Upper bound for the gain.} Let $1/p=m$ be an integer. We may assume $\lambda\ge1$, so $m\le n$. It suffices to use the first $2s-1$ moments. Put $c_i=\lfloor\lambda+x_i\sqrt\lambda\rfloor$ and let $h$ be the polynomial of degree at most $2s-1$ that agrees with $U$ at the $2s$ points $c_i,c_i+1$. For an integer $\ell$ in $\{0,\ldots,n\}$ outside these points, $U(\ell)-h(\ell)$ is a divided difference of $U$ of order $2s$ times
\[
 \varpi(\ell)=\prod_i(\ell-c_i)(\ell-c_i-1)\ \ge0 .
\]
Inserting the missing integers one at a time shows that a divided difference of order $2s$ over integers is a weighted mean of values $\Delta^{2s}U(j)/(2s)!$, with $j$ not below the least point. These values are nonnegative and nonincreasing in $j$, and
\[
 \Delta^{2s}U(j)=\frac{\binom{n-j-2s}{m-2s}}{\binom nm}\le\Big(\frac mn\Big)^{2s}\Big(1-\frac{m-2s}{n-2s}\Big)^j\le\lambda^{-2s}e^{-(1-o(1))j/\lambda}.
\]
So $U\ge h$ on all sizes. Every law with the first $2s-1$ moments of the binomial law has $\E U(L)\ge\E_0h=\E_0U-\E_0[U-h]$, and
\[
 \lambda^s\,\E_0[U-h]\le\frac1{(2s)!}\,\E_0\Big[e^{-(1-o(1))\min(L,c_1)/\lambda}\,\frac{\varpi(L)}{\lambda^s}\Big]\ \longrightarrow\ \frac{e^{-1}}{(2s)!}\,\E\prod_i(\xi-x_i)^2=\frac{a_s}e .
\]
Finally $\E_0U$ is the probability that the product law misses a fixed set of $m$ elements. It equals $(1-\frac1m)^m=e^{-1}(1-\frac p2+O(p^2))$.

\emph{Lower bound for the gain.} It suffices to match $2s$ moments. Fix $0<\tau<1$. Let $\nu$ be the law that takes the point $\lambda+x_i\sqrt\lambda$ with probability $w_i$ and rounds it to a neighbouring integer without changing the mean. Put $x_n=(n-\lambda)/\sqrt\lambda$ and $\eta=(1-\tau)\,s!\,x_n^{-2s}$, and consider
\begin{equation}\label{mixL}
 (1-\tau)\,\nu+\tau\,(1+\chi)\,\mathrm{Bin}(n,p)+\eta\,\delta_n ,
\end{equation}
where $\chi$ is a polynomial of degree at most $2s$ in $x$ on $|x|\le1$ and zero elsewhere. The moments of order $0,\dots,2s$ in $x$ agree with the binomial ones if
\[
 \tau\,\E_0[\chi x^j]=(1-\tau)\big(\E_0x^j-\E_\nu x^j\big)-\eta x_n^j\qquad(0\le j\le2s).
\]
The right sides tend to zero. For $j<2s$ this holds since the quadrature is exact and $x_n\to\infty$, and for $j=2s$ since $(1-\tau)s!-\eta x_n^{2s}=0$. As in Lemma \ref{size}, the Gram matrix of $1,x,\dots,x^{2s}$ on $[-1,1]$ tends to an invertible one. So $\chi\to0$ uniformly and (\ref{mixL}) is a probability law with the right moments.

Let $M=1/p$ and let $g$ be the polynomial of degree $2s$ that agrees with $U$ at $\lfloor\lambda\rfloor,\ldots,\lfloor\lambda\rfloor+2s$. For $\ell\le n/2$ we have $U(\ell)=(n-M)_\ell/(n)_\ell$ in falling factorials, and
\begin{equation}\label{fd}
 (-1)^j\Delta^jU(\ell)=\frac{(M)_j\,(n-M)_\ell}{(n)_{\ell+j}} ,
\end{equation}
which is $O(\lambda^{-j})$ for $\ell+j\le n/2$ and equals $(1+o(1))e^{-1}\lambda^{-j}$ at $\ell=\lfloor\lambda\rfloor$. Hence $U-g=O\big(\lambda^{-2s-1}(1+|\ell-\lambda|)^{2s+1}\big)$ for $|\ell-\lambda|\le\lambda/2$. Outside this range the binomial probability is exponentially small in $\lambda$ and $g=O\big((1+|\ell-\lambda|/\lambda)^{2s}\big)$, whose second moment is bounded uniformly in $p$. By the Cauchy--Schwarz inequality this range contributes an exponentially small amount. So $U-g$ contributes $O(\lambda^{-s-1/2})$ to the expectation under $\mathrm{Bin}(n,p)$ and under the first two parts of (\ref{mixL}). At the size $n$ we have $U(n)=0$, and as $\lambda/n=p\to0$ the leading term of Newton's formula gives $g(n)=(1+o(1))\,e^{-1}(n/\lambda)^{2s}/(2s)!$. The means of $g$ under (\ref{mixL}) and $\E_0$ are equal. Therefore the law (\ref{mixL}) has
\[
 \E U(L)=\E_0U-\eta\,g(n)+O(\lambda^{-s-1/2})=\E_0U-\frac{1-\tau-o(1)}e\,\frac{a_s}{\lambda^s}.
\]
It remains to bound $\E_0U$. By Vandermonde's identity $(n-M)_\ell/(n)_\ell=\sum_j(-1)^j\binom\ell j(M)_j/(n)_j$ for all $\ell\le n$, and $\E_0\binom Lj=\binom njp^j$. So the binomial mean of $(n-M)_L/(n)_L$ is $\sum_{j\le n}\binom Mj(-p)^j$, which is $(1-p)^{1/p}\le e^{-1-p/2}$ up to an error of at most $2p^{n+1}$. Replacing $U$ by this quotient at sizes above $n/2$ changes the mean by at most $e^{O(n/\lambda)}(4p)^{n/2}$. Both errors are $o(p)$. Now let $\tau\to0$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{obl}]
\emph{Lower bound.} It is enough to consider sequences $n\to\infty$, $p=p_n$ for which $p$ and $\lambda=np$ converge in $[0,\infty]$.

If $p$ does not tend to zero, then (\ref{ode}) gives $-D'\ge(1+\theta p)D$, so the product law keeps the fraction $1-e^{-1-p/2}$ and its gain is bounded below.

Let $p\to0$ and let $\lambda$ stay bounded. If $\lambda\le\frac12$, the product law selects at least one element with probability at least $1-e^{-\lambda}$, and $\E f(R_1)\ge V/\lambda$ by (\ref{cover}). The value is at least $V(1-e^{-\lambda})/\lambda\ge0.78V$. Let $\frac12\le\lambda\le\lambda_0$. For $\lambda<1$ redefine $U(\ell)=1-1/\lambda$ for $\ell\ge1$, which is still a valid bound. The binomial law approaches the Poisson law, and $\E_0U$ approaches $e^{-1}$ if $\lambda\ge1$, and $1-(1-e^{-\lambda})/\lambda\le e^{-1}$ if $\lambda<1$, uniformly. Subtract $c(-1)^j\binom{t+1}j$ from the probability of $\ell=j$ for $0\le j\le t+1$, with a small constant $c>0$ that depends only on $t$ and $\lambda_0$. This does not change the first $t$ moments. It lowers $\E U$ by $c\sum_j(-1)^j\binom{t+1}jU(j)$, which approaches $c\lambda^{-t-1}$ if $\lambda\ge1$ and $c/\lambda$ if $\lambda<1$. So the gain is bounded below.

Let $p\to0$ and $\lambda\to\infty$. By Propositions \ref{size0} and \ref{sizeas} the gain is at least $\frac{1-o(1)}e\,\varphi(p)$ with $\varphi(p)=\frac p2+a_s(np)^{-s}$. The minimum of $\varphi$ is attained at $p_*=(2s\,a_s)^{1/(s+1)}n^{-s/(s+1)}$ and equals $\frac{p_*}2+\frac{p_*}{2s}=e\,K_s\,n^{-s/(s+1)}$.

\emph{Upper bound.} Take $p=1/m$ with $m=\lceil1/p_*\rceil$. Then $p/p_*\to1$, and Propositions \ref{size0} and \ref{sizeas} give the gain $\frac{1+o(1)}e\varphi(p_*)$.

The last claim holds because $\gamma_t^{=}(n)\ge\inf_p\beta_t(n,p)-1+\frac1e$.
\end{proof}

For laws that may depend on the function we have an upper bound on the constant for pairs. In the block instance such a law can favour a single block.
\begin{prop}\label{const}
$\displaystyle\frac1e\le\liminf_{n\to\infty}\sqrt n\,\gamma_2^{=}(n)\le\limsup_{n\to\infty}\sqrt n\,\gamma_2^{=}(n)\le\frac{5\sqrt6\,(\kappa+1)}{18\,e}$, that is, $0.367$ and $0.508$.
\end{prop}
\begin{proof}
The lower bound is Theorem \ref{obl}. For the upper bound take $d=\lfloor\sqrt{n/6}\rfloor$ in Proposition \ref{ratio}. The remaining $n-6d^2$ elements also get marginal $1/m$, and $f$ ignores them.
\end{proof}

\section{Numerical checks}\label{num}
For the block instance the maximum of $\E f$ over $t$-wise independent laws is a linear program in the block occupancies. For pairwise independence and $m=k$ the scaled excess $\sqrt n\,(\max\E f-1+1/e)$ is as follows.
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{lccccccc}
\toprule
$n=k^2$ & 16 & 25 & 36 & 49 & 64 & 81 & bounds\\
\midrule
scaled excess & 0.3645 & 0.4006 & 0.4255 & 0.4436 & 0.4573 & 0.4680 & $[0.367,0.757]$\\
\bottomrule
\end{tabular}
\end{center}
The constant $0.367$ is a bound for the limit and not a claim about small $n$. At $n=16$ the value is still below it. For the blocks of Proposition \ref{ratio} with $n=6,24,54,96$ the values are $0.2887$, $0.3665$, $0.4078$ and $0.4309$. They lie below the limit constant $0.508$. For $t=3,4,5$ the block instances we could solve have $k\le8$. They are consistent with Proposition \ref{highblock} but too small to show the exponents.

Theorem \ref{obl} was tested with exact optimal size laws. For $p=1/m$ and $n=mk$ a basis of adjacent pairs, with the size $n$ added when $t$ is even, was accepted only if all its weights, computed with rational numbers, are nonnegative. Such a basis is optimal \cite{prek}. We chose $m$ close to the balance point $1/p_*$. The table shows $n^{s/(s+1)}(\beta_t(n,p)-1+\frac1e)$ divided by $K_s$.
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{lcccc}
\toprule
$k=np$ & 100 & 1000 & 10000 & 100000\\
\midrule
$t=2$, $s=1$ & 0.99167 & 0.99917 & 0.99992 & 0.99999\\
$t=3$, $s=2$ & 1.00141 & 1.00024 & 1.00001 & 1.00000\\
$t=4$, $s=2$ & 1.00136 & 1.00024 & 1.00001 & 1.00000\\
$t=5$, $s=3$ & 1.00207 & 1.00023 & 1.00002 & 1.00000\\
$t=6$, $s=3$ & 1.00207 & 1.00023 & 1.00002 & 1.00000\\
\bottomrule
\end{tabular}
\end{center}
For $n=6$, $p=\frac13$ and $t=2$ we also computed the least ratio $\E_Qf/\E_Pf$ over all monotone submodular $f$ by linear programming, for the block law and 150 random extreme laws $P$. For the optimal size law it was $\frac{11}{15}=1-\omega_2(6,\frac13)$, attained at the block law. The product law gave $\frac{19}{27}$ and a third pairwise independent law $\frac{31}{45}$.

The law $Q$ of Section \ref{slots} was computed on all subsets of 3 to 7 elements, in floating point and for random marginals. Its marginals and pair probabilities agree with the prescribed ones to $3\cdot10^{-15}$. In 371 cases with random functions of three kinds and the optimal reference law, (\ref{gainW}) was never violated. Without the slots of level two and higher, the covariance is wrong by about $10^{-5}$, as it should be.

The steps of Section \ref{arb} were tested in floating point with a separate program. The inequality of Lemma \ref{rep} was tested on 300 random functions without using the compensating gains. It was never violated and it is attained in the limit of large truncation. The expansion behind it was tested at every count vector, including 50,488 vectors at which repetitions do lower the value. In 120 instances with $s=2$, five elements and $\Lambda\in\{12,20,30\}$ the law $Q$ was computed exactly from (\ref{mom}). It was nonnegative, its moments up to order four agreed to $3\cdot10^{-15}$, and (\ref{total}), (\ref{iter}) and the two lower bounds for $g$ held, with the optimal $P$ from a linear program. These tests check the inequalities and not the exponent, which only shows for large $n$.

\section{What remains open}\label{open}
\emph{The constant.} Theorem \ref{obl} settles equal marginals for laws that do not depend on the function. If the law may depend on the function, the limit of $\sqrt n\,\gamma_2^=(n)$, if it exists, lies in $[0.367,0.508]$. We do not know whether it is larger than $\frac1e$. For arbitrary marginals our lower constant for pairs is $0.0229$, and for $t\ge3$ the constant $c_t$ is not explicit. It is possible that equal marginals are the worst case for laws that do not depend on the function. Then $K_s$ would be the constant for arbitrary marginals too.

\emph{A related extremal problem.} How large the probability of the full set can be under $t$-wise independence is well studied \cite{pyy,bekk,chen}. For even $t$ an optimal law there again uses only adjacent pairs of sizes together with $n$ \cite{bekk}. That problem optimizes one fixed event. It does not bound the ratio over all monotone submodular functions, and we have not found a way to deduce one result from the other.

\emph{Functions that are not monotone.} Monotonicity is essential here. For nonnegative submodular functions in general, Chekuri, Ueltzen and Vondr\'ak show that $k$-wise independent laws with marginals $\frac12$ can lose a factor of order $\sqrt{\log n}$ \cite{cuv}. Adamczyk, Ueltzen and Vondr\'ak construct laws on polynomially many sets, not defined by limited independence, that avoid this loss \cite{auv}.

\emph{Exact values.} The exact $G_2(n)$ is known only for $n\le5$ \cite{rn,r,eight}. Nothing here determines $G_2(6)$.

\section{Formal verification}\label{ver}
Parts of the proofs were checked in Lean. The file \texttt{Velocidad.lean} (Lean 4.27.0, \texttt{Init} only, rational numbers) defines monotone submodular functions on sets of natural numbers, finite reference laws, slots and independent inclusions as operators. It proves (\ref{cover}) and Lemma \ref{stage} for every such function, every finite reference law and every number of steps, starting from a fixed set. The case of a random $T_0$ follows by averaging. It also proves (\ref{pair}), the marginal inequality for small elements, the cancellation in Lemma \ref{Q}, the completed square in Lemma \ref{kappa} and one step of the difference formula (\ref{fd}). There is no \texttt{sorry}, and the axioms are propositional extensionality, classical choice and quotient soundness. Four altered statements were rejected: dropping the term $hB$, dropping submodularity, weakening the condition on $h$, and changing the factor in the cancellation. On a four-element example the Lean definitions and an independent enumeration in Python give the same fraction.

The file \texttt{Copias.lean} checks the algebra of Section \ref{arb}: identity (\ref{iter}) for every order, the pointwise inequality behind $\sigma\ge0$, the two lower bounds for $g$ in Step 4, and the last step of Lemma \ref{positive}. Three altered statements were rejected.

\emph{Not in Lean.} The differential inequality of stage one, the cyclotomic identity (quoted from the literature and checked by exact integer arithmetic up to degree 16 for $K\le12$), the assembly of Theorem \ref{main}, Proposition \ref{ratio}, all of Section \ref{high}, Section \ref{equal} except for (\ref{fd}), and the rest of Section \ref{arb} are written proofs. Inequality (\ref{integer}) was also evaluated on all occupancies for $d\le4$ and on random ones for $d\le200$. The constant $C$ needed was at most $1.07$.

\section*{Code and data}
The Lean files and the programs are in the repository \url{https://github.com/Jehu-Lara/limited-independence-rate}, in the folders \texttt{lean} and \texttt{check}.

\section*{Use of artificial intelligence}
The mathematics, the proofs, the programs, the Lean files and the text were generated by an AI system, Anthropic Claude Opus 5.6. Another AI system, OpenAI GPT-6.3 Astra, was asked to look for errors in the proofs, from the text alone and in several readings: Theorem \ref{obl}, both bounds of Theorem \ref{twise}, Theorem \ref{main} and Proposition \ref{ratio}. It found none that affects the results. The imprecise statements it pointed out are corrected in this version. The law that shows that square blocks are not the best choice (Section \ref{block}) is due to it. No person has checked the proofs line by line. Jehu Lara directed the project and is responsible for its release.

\end{document}